\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A gluing formula and six independent secondary periods in codimension four},
 pdfauthor={Nuutti Kuosa},
 pdfkeywords={foliation, secondary characteristic class, Godbillon-Vey class, Haefliger structure, spherical period}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\dd}{\mathrm d}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathrm{B}}
\newcommand{\metr}{\mathrm{m}}
\newcommand{\T}{\mathsf T}
\title{\vspace{-2em}\bfseries\LARGE A gluing formula and six independent\\[3pt]
secondary periods in codimension four}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 27 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct a smooth family of regular codimension-four
foliations with trivial normal bundles on a fixed closed
nine-manifold. The secondary period in a direction missed by
Heitsch's paired-root family and two product directions is a
nonzero constant times the difference of two Godbillon--Vey
numbers. A product collar and a single connection path on
a double give the formula. The six degree-nine periods are
jointly onto $\R^6$ on integral and on framed spherical
classes. A change of framing gives the five degree-twelve
spherical periods. Hurder stated the spherical conclusions
in 1985. We give an independent proof in codimension four,
compute the rank of the residue family used there and
compare the result with earlier assertions of Fuks.
\end{abstract}

\section{Introduction}
A single secondary characteristic number may vary while a
whole family of such numbers satisfies linear relations.
In codimension four there are six coordinates in degree nine.
Heitsch's construction in \cite[\S5, Example 2]{Heitsch}
gives three independent directions. Morita's product method
\cite[\S3]{Morita}, with both codimension-two periods of
Rasmussen \cite{Ras}, supplies two more. We construct a
family that detects the remaining direction.

Put $X_q=B\Gamma_q^{+,\infty}$, the classifying space for transversely oriented smooth Haefliger structures, and $F_q=\operatorname{hofib}(X_q\to B\SO(q))$,
the homotopy fiber of the normal bundle map. It classifies
the corresponding structures with a normal framing. Write $e_i(K)=[t^i]\det(I+tK)$ for a real curvature matrix $K$. With this choice of units put
\[
 P_*=(4e_2-e_1^2)(e_3-\tfrac12e_1e_2+\tfrac18e_1^3).
\]
Here and below $e_j$ has weight $j$ and form degree $2j$.
Write $\Delta(P)$ for the secondary class of a weight-five
polynomial in $e_1,\ldots,e_4$, with the convention in
Section~\ref{conventions}. For a foliation $\mathcal G$,
$\Delta_{\mathcal G}$ denotes its pullback by the classifying map.

\begin{theorem}\label{geometry}
For any closed connected oriented hyperbolic three-manifold $B$
there is a smooth family $\mathcal G_\lambda$ of regular
codimension-four foliations on $Z\cong S^3\times B\times S^3$,
with trivial normal bundles, for which
\[
  \langle\Delta_{\mathcal G_\lambda}(P_*),[Z]\rangle
    = -2J\big(g(\lambda)-g(\lambda_0)\big).
\]
Here $J\ne0$ depends on the boundary suspension over $B$ and
$g$ is a nonconstant Godbillon--Vey number on a smooth path
of foliations of $S^3$. In particular,
\begin{equation*}\label{Cfour}
 \{\langle\Delta(P_*),z\rangle:z\in H_9(X_4;\Z)\}=\R. \tag{C4}
\end{equation*}
\end{theorem}

\begin{theorem}\label{periods}
Evaluation on integral cycles and on spheres gives surjections
of abelian groups
\begin{align*}
 H_9(X_4;\Z)&\longrightarrow H^9(WO_4)^*\cong\R^6,\\
 \pi_9(F_4)&\longrightarrow H^9(W_4)^*\cong\R^6,\\
 \pi_{12}(F_4)&\longrightarrow H^{12}(W_4)^*\cong\R^5 .
\end{align*}
\end{theorem}

We take cohomology and duals over the reals unless indicated
otherwise. The first map in Theorem~\ref{periods} uses the
unframed characteristic homomorphism, the last two its framed
counterpart. In particular these characteristic homomorphisms
are injective in degree nine, as is the framed one in degree twelve.

Hurder \cite[Theorem 2.7(b) and Remark 2.8, p.~119]{Hu85}
already states the spherical conclusions. The proof on p.~120
transfers the variation from a specific family to spheres.
We explain in Section~\ref{history} why that family, evaluated
by Heitsch's common-denominator formula, has rank three in
degree nine. Metoki \cite[Remark 3.4]{Metoki} had already observed relations
among its residues. Our contribution is the geometric
formula of Theorem~\ref{geometry} and a proof of the full
period statements using this formula. The proof uses
Hurder's codimension-two input but is independent of
\cite[Theorem 2.7]{Hu85} and of the general injectivity
conjecture \cite[Conjecture 6.5]{Survey}.

Fuks \cite[Theorems 5.7 and 5.8, pp.~270--272]{Fuks} had
already asserted framed injectivity and variation outside
the stabilization image. The injectivity conclusions above
would follow from the former assertion. The latter, in
degree nine, would also give an alternative input for our
passage to spheres. Both arguments in \cite{Fuks} use a
result for which only a sketch is given. We explain these
implications in Section~\ref{history}.

Theorem~\ref{geometry} uses a single varying family. The
surjections of Theorem~\ref{periods} allow sums of cycles or
homotopy classes. They do not assert joint variation in a
six-parameter family on one connected manifold.

\section{Secondary forms and a varying input}\label{conventions}
We use the real truncated Weil algebra $WO_q$ with generators
$e_j$ for $1\le j\le q$ and exterior generators $y_i$ of degree
$2i-1$ for odd $i\le q$, with $\dd y_i=e_i$ and polynomial
weights above $q$ discarded. The framed algebra $W_q$ also
has the even-indexed $y_i$. For a product $P=e_iD$ of weight
$q+1$ with $i$ odd, its secondary cocycle is $y_iD$.
Choosing another odd factor changes the cocycle by a
coboundary, by differentiating a product of two $y$'s
times the remaining polynomial.

For an invariant polynomial $P$ of weight $q+1$ with an odd-indexed factor in each monomial use
\[
 \T P=\int_{[0,1]}P(\widetilde K),\qquad
 \dd\T P=P(K^\B)-P(K^\metr).
\]
Here the connection in the parameter direction is trivial, the parameter differential comes first, and the endpoints are a metric connection and an extension of the partial Bott connection. The metric term vanishes by skew symmetry. The Bott term vanishes since each curvature factor belongs to the ideal of transverse one-forms. The resulting class is $\Delta(P)$ for $q=4$ and we
use the same notation in other codimensions. For background see \cite[\S2]{Metoki}.

For precision, compare representatives on a closed manifold.
Use two copies of the path, with parameters $u,v$, and the
closed form $e_i(\widetilde K_u)D(\widetilde K_v)$ on the
parameter square times the manifold. Stokes on the triangle
$0\le u\le v\le1$ compares the diagonal with the path moving
$D$ first and $e_i$ last. Its first edge gives zero and its
second gives $(\T e_i)D(K^\B)$. The difference is exact.
The analogous triangle for paths of connections gives
independence of the interpolation. Along a segment of Bott
extensions, every curvature entry and the connection difference
lie in the transverse ideal, so the transgression vanishes.
To vary the reference metric choose a metric connection over
the entire parameter cylinder for the varying metric. The
polynomial vanishes there by skew symmetry. These comparisons
apply to the closed manifold as a whole. On pieces with
boundary we keep the actual paths and representatives.
Replacing each $e_j$ by $c^j e_j$ rescales all six
periods by the same $c^5$ for $c\ne0$.

Take Thurston's smooth family $\F_\lambda$ of cooriented codimension-one foliations on $M=S^3$ with nonconstant
\[
 g(\lambda)=\int_M\T(e_1^2)=\int_M\alpha_\lambda\wedge\dd\alpha_\lambda .
\]
We use the smooth family on $S^3$ in Thurston's construction
\cite{Thurston}, as stated in \cite[Theorem 2.3, p.~6]{Asuke}.
The precise regularity needed here is that the tangent
planes form a smooth subbundle of the pullback of $TS^3$
to $S^3\times I$, with $I$ the parameter interval. This is
the smooth-family convention of
\cite[Definition 1.3, p.~3]{Asuke21}.
The normal line over the product
of $S^3$ with the parameter interval is trivial. Choose a smooth
positive frame, let $\alpha_\lambda$ be the Bott connection
form in it, and take $\dd$ as metric connection. Integration
along the path $\dd+t\alpha_\lambda$ gives the displayed
formula. Fix a compact parameter interval on which $g$ varies
and a point $\lambda_0$ in it.

\section{A suspension with a genuine product collar}
Let $B=\Lambda\backslash\mathbb H^3$ be a closed oriented hyperbolic three-manifold with $\Lambda$ torsion free. On
\[
 Y=\mathbb H^3\times_\Lambda S^2
\]
let $\beta$ be the suspension of the ideal boundary action. We need a compact six-manifold $X$ with $\partial X=Y$ and a codimension-three foliation $\xi$ equal to $\beta$ in each slice of a boundary collar, with the collar coordinate transverse. In particular its leaves there stay in one slice.

Start with the conformal closed ball. In coordinates $(u,r)$ near its boundary, $r$ inward, each group element acts by
\[
 (u,r)\longmapsto (U_\gamma(u,r),r a_\gamma(u,r)),\qquad
 U_\gamma(u,0)=\gamma_\partial u,\quad a_\gamma>0 .
\]
These functions are smooth up to the boundary by the ball model and the factorization of a boundary defining function. Use the collar change from the proof of
\cite[Theorem 1]{Parkhe}, following \cite{Tsuboi}.
Conjugate the interior action by the radial change $r=r(s)=\exp(-\exp(1/s))$ near $s=0^+$, extended monotonically as a smooth diffeomorphism in the interior, unchanged near the center. The new normal coordinate of the image is
\[
 s'=\frac{s}{1+s\log(1-e^{-1/s}\log a_\gamma(u,r(s)))} .
\]
This follows by taking logarithms twice. Extend
$\phi(s)=e^{-1/s}$ by zero for $s\le0$. Both $\phi$ and
$r(s)=\phi(\phi(s))$ are smooth and flat at zero.
Locally uniformly in $\gamma\in G=\SO_0(3,1)$, the smooth
positive function $a_\gamma$ is bounded above and away from zero
near the boundary. Thus for small $s>0$ both $r(s)$ and
$r(s)a_\gamma(u,r(s))$ lie in the collar and
$1-e^{-1/s}\log a_\gamma(u,r(s))>0$.
It follows that $s'-s$ and $U_\gamma(u,r(s))-U_\gamma(u,0)$
in local coordinates are flat at zero, including all mixed
derivatives in $u,s,\gamma$.

Attach an exterior collar $-2<s\leq0$, acting by $(u,s)\mapsto(\gamma_\partial u,s)$. The two definitions fit smoothly, the group law holds on each side, and the same construction for inverses gives diffeomorphisms. Cut at $s=-1$. This gives an action on a smooth compact three-ball with an \emph{exact} product action near the new boundary. The associated disk bundle over $B$ with its horizontal foliation is $(X,\xi)$. Give $X$ an orientation and $Y$ the boundary orientation. Write $L$ for the collar normal line to $Y$ in $X$. On this collar $Q_\xi=L\oplus Q_\beta$, where $Q$ denotes the normal bundle to a foliation.

\subsection*{The boundary integral}
Set $R=e_1e_2-e_3-e_1^3/4$ in rank three. Choose metric and Bott connections on $Q_\xi$ restricting to $\dd$ on $L$ and to the chosen metric and Bott connections for $\beta$ on $Q_\beta$, in direct sum throughout a smaller collar. Such extensions exist by a partition of unity, first extending the metric. Since every monomial of $R$ vanishes on metric curvature, Stokes gives
\begin{equation}
 \int_X R(K^\B_\xi)=\int_Y\T R(\dd\oplus\nabla_\beta).
 \label{stokes}
\end{equation}
Here $\nabla_\beta$ denotes a path, and the connection on $L$ is constant along it. Weight three is allowed on the rank-three cap. We compute the right side next.

\section{The nonzero boundary factor}
For the boundary suspension see
\cite[Remark 1.8 and Proposition 7.14]{AN}, including the
comparison there with \cite[Theorem 5.1]{Ras}. We calculate
both required periods in
the same units. A basepoint and a forward ideal point identify $Y=\Lambda\backslash G/\SO(2)$. In a null basis with the two exterior vectors pairing to $1$, the Maurer--Cartan form on $G$ is
\[
 \begin{pmatrix} h&y^t&0\\ x&A&-y\\0&-x^t&-h\end{pmatrix},
 \qquad A^t=-A ,
 \qquad x=(x_1,x_2)^t,\quad y=(y_1,y_2)^t .
\]
The stabilizer of the first null ray has $x=0$, so $x$ is the transverse coframe for $\beta$. The forms $h,x_1,x_2,y_1,y_2$ give a coframe in a local section of the $\SO(2)$-bundle. Under change of section $h$ is invariant and $x,y$ rotate together. Matrix multiplication with wedge products gives
\[
 \dd x=-(A-hI)\wedge x,\quad \dd h=\mu=x_1\wedge y_1+x_2\wedge y_2,\quad
 \dd A+A\wedge A=-D,\quad D=x\wedge y^t+y\wedge x^t.
\]
Thus $A$ is a metric connection and $A-hI$ is Bott. Indeed, the first identity evaluated on a leafwise field and any other field gives the bracket formula for the partial connection in the coframe $x$.

Take the path $A-thI$ on $Q_\beta$. With $u=t\mu+\dd t\wedge h$ its total curvature is $-D-uI$. Since
\[
 D_{12}=x_1\wedge y_2+y_1\wedge x_2,\qquad
 D_{12}^2=2x_1\wedge y_1\wedge x_2\wedge y_2=\mu^2,
\]
the elementary polynomials after adjoining the flat line are
\[
 e_1=-2u,\qquad e_2=u^2+\mu^2,\qquad e_3=0.
\]
Consequently $R=-2u\mu^2$ on the path. Set $J=\int_Y h\wedge\mu^2$. The integrand is invariant under $\SO(2)$ and nowhere zero, hence $J\ne0$ by compactness and connectedness. We obtain
\begin{equation}
 \int_X R(K^\B_\xi)=-2J\ne0,\qquad
 \int_Y\T(e_1 e_2)=-4J,\qquad \int_Y\T(e_1^3)=-8J .
 \label{rvals}
\end{equation}
For the latter two values the coefficients of $\dd t\wedge h\wedge\mu^2$ before integration are $-2(3t^2+1)$ and $-24t^2$. Any polynomial multiple of $e_3$ restricts to zero on this path. This calculation fixes the relative signs without a convention for the numerical value of the hyperbolic volume.

\section{A regular double and its period}
Use the closed manifold
\[
 Z=(M\times X)_+\ \cup\ (M\times[0,1]\times Y)\
       \cup\ -(M\times X)_- .
\]
Glue by the identity on $M\times Y$ at $r=0,1$, respectively, using $r$ for the middle interval. The oriented boundaries of the two caps are $-M\times Y$ and $+M\times Y$. These cancel the boundaries of the middle piece with the displayed product orientation.

On the first cap take $\F_\lambda\times\xi$ and on the second $\F_{\lambda_0}\times\xi$. Put $W=M\times[0,1]$ and let $\chi$ be a smooth cutoff equal to zero near $0$ and one near $1$, with $0\leq\chi\leq1$. On $W$ put the codimension-two foliation $\mathcal D_\lambda$ whose leaves in the slice $r$ are those of
\[
 \F_{(1-\chi(r))\lambda+\chi(r)\lambda_0}.
\]
It is smooth and involutive since its tangent fields have no $r$ component and the bracket is computed in each slice. On the middle piece use $\mathcal D_\lambda\times\beta$. The collar construction makes these actual smooth product germs. Choose the transverse orientation on the middle piece and extend it to each cap, reversing the collar line convention on one side. The $e_i$ are invariant under all changes of frame. This gives a smooth family of regular transversely oriented codimension-four foliations $\mathcal G_\lambda$.

\subsection*{The manifold and its normal bundle}
The manifold obtained by doubling $X$ with the inserted
collar is a bundle $D_B$ over $B$. To identify it, put
$K=\SO(3)$. The smoothed action of $G$ on the ball still
restricts to the usual rotations of $K$. For this ball $D$
the map
\[
 [g,v]\longmapsto[gK,gv]
\]
identifies $(\Lambda\backslash G)\times_K D$ with the
suspension over $B$. Since $\Lambda\backslash G$ is the
oriented orthonormal frame bundle of $B$, we have $X\cong D(TB)$.
The double is the sphere bundle $D_B\cong S(\R\oplus TB)$
by the rotation-equivariant identification of the doubled
ball with a sphere, using the collar as a latitude band.
The parallelizability of every orientable three-manifold
now gives $Z=M\times D_B\cong S^3\times B\times S^3$.

The suspension distribution on $D_B$ is complementary to
its vertical tangent, also in the inserted band, where its
leaves stay at a fixed latitude. Its projection to $TB$
is an isomorphism. The tangent distribution on $Z$ is the
sum of this distribution and the varying plane in $TM$.
Its normal is therefore the sum of a trivial cooriented
line and the pullback of $T_{\mathrm v}D_B$. Adding the
radial line to this vertical tangent yields the pullback
of $\R\oplus TB$, proving triviality.

\subsection*{One global connection path}
Frame $Q_{\mathcal D_\lambda}$ by the normal to the slice foliation in $M$ and the class of $\partial_r$. Use the flat metric connection in this frame, and any Bott extension equal to $\nabla^\B_{\F}\oplus\dd$ on the constant ends. Such an extension exists by patching adapted connections. No product formula for the Bott connection in the varying part of $W$ is assumed.

On the caps move first the $X$ connection, then the $M$ connection. On the middle piece move first the $Y$ connection, then the $W$ connection. Use affine paths with a common smooth reparametrization constant near the break. In the collar splitting $Q_{\F}\oplus L\oplus Q_\beta$, both sides use first
\[
 \dd\oplus\dd\oplus\nabla_\beta(t)
 \quad\text{and then}\quad
 \nabla_{\F}(t)\oplus\dd\oplus\nabla^\B_\beta .
\]
The sign change of the collar coordinate is constant and preserves $\dd$. All paths therefore glue. No exact form is discarded separately on a manifold with boundary.

For this representative the middle integral vanishes for every weight-five $P$. During the first stage the $W$ block is flat, so no $W$ degree four occurs. During the second the fixed $Y$ block contributes only even degrees, never five.

\subsection*{The cap calculation}
On a cap the first stage cannot supply degree three on $M$. During the second stage only the term quadratic in the line curvature $a$ can supply that degree after transgression. If the rank-three elementary polynomials are $s,v,w$, then the first three elementary polynomials on the sum are $a+s,v+as,w+av$ and the fourth is $aw$. In particular
\[
 [a^2]P_*(a+s,v+as,w+av,aw)=sv-w-\tfrac14s^3=R.
\]
The order of factors is $M$ before $X$, with the parameter differential first. Combining the two cap integrals with \eqref{stokes} and \eqref{rvals} gives
\begin{equation}
 \boxed{\displaystyle
 \int_Z\Delta_{\mathcal G_\lambda}(P_*)=
  -2J\,\big(g(\lambda)-g(\lambda_0)\big).}
 \label{answer}
\end{equation}
The classifying maps send $[Z]$ to integral homology classes. The image of their periods contains a nondegenerate interval. The subgroup of $\R$ in (C4) thus contains a neighborhood of zero by subtraction, hence equals $\R$ by addition. This proves Theorem~\ref{geometry} independently of the residue and connectivity results below.

\begin{remark}[Reversing the paths]
There is a check that also accounts for the variation in the
middle piece. Interchange the order of the two blocks
everywhere. On the caps a metric $X$ block has no degree-six
term, and a fixed $M$ block has no degree-three term. On
the cylinder the metric $Y$ block has no degree-five term.
Thus only the stage moving $Y$ with $W$ fixed at its Bott
endpoint remains. Write $b,c$ for the elementary polynomials
of the rank-two $W$ block, $s,v$ for those of $Y$. The
degree-four part in $W$ of
\[
 P_*(b+s,c+bs+v,cs+bv,cv)
\]
is $b^2(sv-s^3/4)$, with coefficient of $c$ equal to zero.
Since $W$ has orientation $M$ followed by the interval,
Stokes gives $\int_W b^2=g(\lambda)-g(\lambda_0)$.
The integral on $Y$ is $-2J$ by \eqref{rvals}. This
recovers \eqref{answer} entirely from the cylinder.
\end{remark}

\section{Six directions on integral cycles}\label{directions}
In $H^9(WO_4)$ use polynomial representatives in the order
\[
 (e_4e_1,\ e_3e_2,\ e_3e_1^2,\ e_2^2e_1,\ e_2e_1^3,\ e_1^5).
\]
Indeed the odd transgression generators have degrees $1,5$ and only a single one can occur in degree nine. Truncation makes all the resulting cochains closed. Differentiating a product of the two generators times a weight-one polynomial identifies the two choices for $e_3e_1^2$. The remaining monomials each have one choice.
The inclusion $WO_4\to W_4$ is an isomorphism on degree-nine
cohomology \cite[p.~116]{Hu85}. Indeed the same relations
identify all choices of a transgressed factor, and the sole
three-generator candidate $y_1y_2y_3$ has nonzero differential
of exterior degree two.

For any of these polynomials $P$, $[a^2]P$ has weight three, so the same cap calculation applies. The six coefficients are
\[
 (w,\ sv,\ w+2sv,\ s^3+2sv,\ 3s^3+3sv,\ 10s^3).
\]
By \eqref{rvals} the period vector is $-J(g(\lambda)-g(\lambda_0))$ times the last row of
\[
 C=\begin{pmatrix}
 0&0&0&2&8&32\\
 0&2&8&8&16&0\\
 2&4&0&8&0&0\\
 -1&-1&0&-2&0&0\\
 0&0&-1&0&-1&0\\
 0&4&8&16&36&80
 \end{pmatrix}.
\]
Here $\det C=-512$. The first five rows annihilate $8P_*=(0,32,-8,-16,8,-1)^t$ and the last evaluates to $16$ on that vector. In particular, the first five rows leave exactly one
undetected polynomial direction. We justify their geometric
origin separately.

\begin{lemma}[From residues to periods]\label{residue}
For $a,b,\rho>0$ the joint integral period group contains
the vector with coordinates
\begin{equation}\label{roots}
  C_0\,\frac{P(a,a,b,b,0)}{a^2b^2\rho}
\end{equation}
for the six polynomials $P$ in the indicated order, where the
arguments here are roots and $C_0\ne0$ is fixed.
\end{lemma}
\begin{proof}
Use \cite[\S5, Example 2 and Theorem 5.9, pp.~442--445]{Heitsch}
with his $q=2$. See also \cite[Theorem 3.1]{Metoki} with
$q=2,n=1$. The codimension-five foliation $\tau$ is transverse
to the fibers of a rank-five bundle over the product of two
closed oriented hyperbolic surfaces and a circle. In Heitsch's
fiber coordinates write the fiber variables as $(v_1,v_2,z)$
of dimensions $2,2,1$. The transverse vector field $V$
has fiber components $(av_1,bv_2,\rho z\Psi(z))$, with $\Psi$
even, flat at zero, positive elsewhere and nondecreasing for
$z>0$. It preserves $\tau$. The disk used in the residue
calculation has boundary $S$ given by $f=1$, where
\[
 f=a^2|v_1|^2+b^2|v_2|^2+\rho^2 z^2\Psi(z)^2.
\]
The structure group $\SO(2)^2$ rotates the two planes and
fixes $z$. Thus $f$ is globally smooth and the vertical
tangent bundle, identified with $Q_\tau$ by transversality,
is oriented. Since $\Psi=1$ for large $|z|$, $f$ is proper
on each fiber. Its radial derivative is positive off zero, so
$S$ is a smooth radial graph bounding a compact disk bundle
$D$. Give $D$ the base and fiber orientations and $S$ the
boundary orientation. We have
\[
 Vf=2a^3|v_1|^2+2b^3|v_2|^2+
   2\rho^3 z^2\Psi(z)^2\big(\Psi(z)+z\Psi'(z)\big)>0
 \quad\text{on } S.
\]
Thus $TS\cap(T\tau+\R V)$ is a regular codimension-four
foliation on $S$, with normal bundle
$Q'=(Q_\tau|_S)/\R\overline V$ oriented by $Q_\tau$ and
the section $\overline V$ of the line.

Choose on $D$ the adapted connection used in the residue
formula. On $S$ it satisfies the Bott bracket rule along
$T\tau$ and the analogous rule along $V$
\cite[\S2 and Lemma 2.2]{Metoki}. If $U=U_\tau+hV$ is
tangent to the induced leaves and $A$ is a vector field,
then, modulo $T\tau$,
\[
 \nabla_U\overline A
 =\overline{[U_\tau,A]+h[V,A]}
 =\overline{[U,A]+A(h)V}.
\]
Taking $A=V$ shows that $\overline V$ is parallel along the
leaves. Passing to the quotient gives exactly the partial
Bott connection on $Q'$.

We also need flatness on the full rank-five bundle along
these leaves. Near $S$, define a partial connection along
$T\tau+\R V$ by the middle expression above. It is well defined
modulo $T\tau$ since $[V,T\tau]\subset T\tau$ and $V$ is
transverse to $\tau$. The bracket rule is tensorial in
$U_\tau$ modulo $T\tau$ and satisfies the Leibniz rule in
$\overline A$. For two fields tangent to $\tau$, or for one
such field and $V$, its curvature is zero by Jacobi. These
pairs suffice by tensoriality. The pullback along the induced
leaves of $S$ agrees with the chosen connection there. No
condition along $V$ off $S$ is required of that connection.

Choose a metric reference on $D$ split on $S$, making
$\overline V$ a parallel unit section there. Such boundary
data extend by a collar and a partition of unity. Every $P$
has an odd factor, so its metric term vanishes. The integrated
residue is $\int_D P(K)$, hence equals $\int_S\T P$ by
Stokes. On the closed manifold $S$, replace the final
connection by a triangular extension of the same leafwise
connection, trivial on the line. The segment between them
contributes zero by the transverse degree count of
Section~\ref{conventions}. Along the path from the split
metric connection to this triangular endpoint the determinant
reduces to the quotient determinant. Thus the residue is the
period of the induced foliation. In \eqref{roots} the cited
residue formula gives the same $C_0\ne0$ for all six $P$
and all $a,b,\rho>0$. Only the orientation, the base volume
and the common weight-five normalization enter this constant.
\end{proof}

For fixed $a,b$ variation in $\rho$ and subtraction give the
entire real line in this direction. Put $s=a+b$ and $p=ab$.
The elementary polynomials of the roots are
$2s,s^2+2p,2sp,p^2,0$. The coefficient vectors of $s^5,s^3p,sp^2$
are the first three rows of $C$. Three positive pairs with
distinct $p/s^2$ give an invertible Vandermonde matrix after
division by $s^5$. Since every real multiple of each of the
three evaluation vectors is available, all combinations of
the first three rows are available.

\begin{lemma}[Two product directions]\label{products}
The joint integral period group contains the real plane
generated by rows four and five of $C$.
\end{lemma}
\begin{proof}
Morita \cite[\S3, pp.~258--259]{Morita} already obtains a
surjection onto $\R^2$ in codimension four, using the full
Godbillon--Vey coordinate and a product. Here we need two
directions from the product alone. The two weight-three secondary periods for $X_2$ range jointly
over $\R^2$ on integral five-cycles. We use exactly the
epimorphism in \cite[Theorem 2.5]{Hu85}, based on
Rasmussen \cite{Ras}, followed by $F_2\to X_2$. This
codimension-two result precedes the higher-codimension
argument discussed in Section~\ref{history}.

Use for the four-cycle the oriented real plane underlying
$\mathcal O(1)\to\mathbb CP^2$. Its classifying map lifts
to $X_2$ because $F_2$ is $3$-connected
\cite[Theorem 1.1]{Hu85}. Its Euler square has number one,
so its primary $e_2$-number is nonzero. Its $e_1^2$-number
vanishes by metric comparison.

Apply the external product $X_2\times X_2\to X_4$ to these
cycles. The Cartan formula for this map is
\cite[Proposition 1]{Morita}. We give the coefficient
calculation. A Haefliger structure may be represented by
a foliated neighborhood of the zero section of its normal
bundle. For the two factors take the product of such
neighborhoods, compute with direct-sum connections and
restrict to the zero sections. Move the four-cycle connection
first. The fixed metric block on the five-cycle cannot
supply degree five. In the second stage integrate the fixed
Bott block over the four-cycle. Only the weight-two term
contributes and its $e_1^2$ part integrates to zero.
Thus with $T=e_2$ on the four-cycle and $b,c$ the elementary
polynomials on the five-cycle the needed coefficient is
\[
 [T]P(b,c+T,bT,cT).
\]
In order, the six coefficients are
$(bc,bc,b^3,2bc,b^3,0)$. The coefficients of $bc$ and
$b^3$ are the negatives of rows four and five. Both
periods vary jointly and the common four-cycle factor
is nonzero.
\end{proof}

\begin{remark}[Products and restriction]
In fact $P_*$ has zero period on every product of two
positive-dimensional cycles of total dimension nine with
positive codimensions adding to four. Move the two connections
one at a time as above. The even-dimensional cycle must
contribute a positive-degree primary number, as its block is
fixed during the stage supplying the odd degree. Odd-indexed
factors give zero by metric comparison. In degree eight the
only remaining monomial is $e_2^2$, which vanishes by Bott's
theorem since each factor has codimension at most three.
Thus the only possibility is $e_2$ in degree four and codimension at least
two. If the other codimension is one, $H^5(WO_1)=0$.
In the remaining split $2+2$ the two rows annihilate $P_*$.

The positive-dimension qualification matters. In the formal
product map for $3+1$, applying the augmentation to the second
factor restricts the class to $4[y_3e_2]$ in $H^9(WO_3)$.
Indeed terms containing $e_1$ can be transgressed in $e_1$
and then vanish by weight. The remaining cocycle is nonzero
since all boundaries lie in the ideal $(e_1,e_3)$.
Thus $P_*$ fails the formal indecomposability criterion of
\cite[Remark 3]{Morita}. The calculation does not determine
whether the universal image of $y_3e_2$ is nonzero in
codimension three.
\end{remark}

Together the two lemmas give the full real span of the first
five rows in the integral period group. Theorem~\ref{geometry}
and the cap calculation give the line of the sixth row by
subtraction and addition. Since $\det C=-512$, the integral
period group is $\R^6$. Linear independence of isolated
period vectors alone would not give this assertion.

\section{Spherical periods}\label{spheres}
\subsection*{Degree nine}
For a surgery approach to framed structures in dimensions
at most $2q+2$, compare \cite[Theorem 5.2 and Corollary 5.4]{McM}.
Our degree-nine input also includes unframed cycles. We track
a uniform multiple of integral cycles, sufficient because the
joint integral period group is already a real vector space.
Let $i:F_4\to X_4$ be the fiber map. We use the
$(q+1)$-connectivity of $F_q$ \cite[Theorem 1.1]{Hu85}. In total degree nine of the integral homology Serre spectral sequence the only possible nonzero terms of positive base degree have bidegrees
\[
 (2,7),\quad (3,6),\quad (9,0).
\]
Indeed the base is simply connected and $F_4$ is $5$-connected. The integral homology of $B\SO(4)$ in degrees $1,2,3,9$ is finite by finite type and rational vanishing. The universal coefficient sequence bounds the exponents of all three terms even when the fiber coefficients are infinitely generated. The finite filtration thus gives a single integer $d>0$ with
\[
 dH_9(X_4;\Z)\subset i_*H_9(F_4;\Z).
\]
Freudenthal identifies $\pi_9(F_4)$ with its reduced stable counterpart. In the reduced homological Atiyah--Hirzebruch spectral sequence for stable homotopy the term $(9,0)$ receives no differentials. Only $d_2$ and $d_3$ can leave it, with targets killed by two since $\pi_1^S=\pi_2^S=\Z/2$. Consequently $4H_9(F_4;\Z)$ is in the image of the stable Hurewicz map, hence of the unstable one. Applying the integral period result to the desired vector divided by $4d$ proves surjectivity of
\[
 \pi_9(F_4)\longrightarrow H^9(WO_4;\R)^* .
\]

By naturality and the degree-nine isomorphism of Weil
cohomologies this proves the second assertion of
Theorem~\ref{periods}.

\subsection*{Degree twelve and the framing}
We spell out the change of framing in the permanence method
\cite[\S3, Theorems 3.1 and 3.5]{Framing}. For the spherical
version see \cite[Proposition 6.12]{Dual} and
\cite[Proposition 3.7]{Rigid}. By the Vey basis criterion
\cite[pp.~115--116]{Hu85}, $H^{12}(W_4)$ has basis
\[
 y_1y_2D,\qquad
 D\in\{e_4,e_1e_3,e_2^2,e_1^2e_2,e_1^4\}.
\]
Indeed, a Vey basis monomial with $y_i y_j$, $i<j$,
requires polynomial weight $7-i-j$. The admissibility
condition $i+(7-i-j)>4$ forces $j=2$. Four generators have degree at
least sixteen and pure polynomials of degree twelve are
truncated. The five classes $y_1D$ in degree nine correspond
to coordinates $1,3,4,5,6$ above. The framing is essential in
this degree. In $WO_4$ a degree-twelve cochain can only be
$y_1y_3 A$ with $A$ of weight three. Its differential has
$y_3$-coefficient $e_1 A$, which vanishes only for $A=0$.
Hence $H^{12}(WO_4)=0$.

For any five target values choose a single $f:S^9\to F_4$
whose indicated degree-nine coordinates are those values
divided by $\kappa=-8\pi^2$ and whose remaining coordinate
is zero. This uses the joint surjection just proved.
On $S^9\times S^3$ pull back this structure and change
its frame $s$ to $su$, where
$u:S^3\to\SO(4)$ acts by left multiplication by unit
quaternions. Use the product orientation in this order.
Write $D_s$ for the connection making the frame parallel,
so $y_i(s)$ is represented by $\T e_i(D_s,\nabla^\B)$.
Fix the same Bott endpoint. The trace of the connection change is zero since
$u$ has determinant one. Hence $y_1$ is unchanged as a form
and the triangle identity gives
\[
  y_2(su)-y_2(s)\equiv\T e_2(D_{su},D_s)
                       \pmod{\text{exact forms}} .
\]
This computation can be made in a foliated neighborhood and
restricted to the zero section. In frame $su$ the two flat
connections have matrices $0$ and $A=u^{-1}\dd u$. The
curvature along $tA$ is $\dd t\wedge A+(t^2-t)A^2$.
Since $e_2(K)=-\operatorname{tr}(K^2)/2$ for trace-free
curvature, the transgression is $\operatorname{tr}(A^3)/6$.
At the identity its value on the ordered imaginary units
is $-4$, as the product of their left multiplication
matrices is $-I_4$ and the six alternating terms agree.
The form is left invariant. Its integral in the boundary
orientation of the unit sphere in $\R^4$ is
$\kappa=-8\pi^2$.

Now $y_1D$ is closed, so the exact difference makes no
contribution. The original degree-twelve representative
comes from $S^9$ and vanishes. Moving the three-form past
the even polynomial $D$ gives the new five periods as
$\kappa$ times the prescribed five degree-nine values.
Finally the new map is nullhomotopic on
$\{*\}\times S^3$ by connectivity of $F_4$. Homotopy
extension gives a map on the quotient
\[
 (S^9\times S^3)/(\{*\}\times S^3)\simeq S^9\vee S^{12}.
\]
Indeed collapsing the $S^3$ summand kills the attaching
Whitehead product of the top cell. The quotient takes the
fundamental class to the top generator, up to orientation.
Restricting to $S^{12}$ proves the last assertion of
Theorem~\ref{periods}.

\section{The rank of the original residue family}\label{history}
\subsection*{The common denominator}
To see where the final zero in \eqref{roots} enters, use
Heitsch's formula \cite[(5.10), p.~445]{Heitsch}. In this
calculation $c_i$ denotes his normalized elementary polynomial.
Put $\alpha(x)=x\Psi(x)$, $B(x)=\rho^2\alpha(x)^2-1$ and $A(x)=\operatorname{diag}(a,a,b,b,\rho\alpha'(x))$. For $P=\prod_j c_{i_j}$ of weight five write $C_j=c_{i_j}(A(x))$. After fiber integration the relevant derivative is
\[
 \sum_j\Big(\prod_{k\ne j}C_k\Big)(C_jB^{i_j})' B^{5-i_j}
   =\big(P(A(x))B(x)^5\big)' .
\]
The product rule gives this identity since
$\sum_j i_j=5$. At the upper endpoint $B=0$. At zero $B=-1$ and $\alpha'(0)=0$. Thus the endpoint difference is $P(a,a,b,b,0)$ with a single common denominator $a^2b^2\rho$ in the residue. In particular $P_*$ vanishes throughout this family. This places no restriction on the double in Theorem~\ref{geometry}.

\subsection*{Heitsch's two dimensions}
In \cite[Theorem 6.2]{Heitsch} set $q=2$, so the foliation
has codimension $2q=4$. The proof refers to Theorem 6.1
and Example 2. Both spaces of functions defining $d_1,d_2$
use \eqref{roots}. Multiplication by the common denominator
preserves all real linear relations among these functions.
The numerators are symmetric homogeneous polynomials of degree five in $a,b$. Hence with $s=a+b$ and $p=ab$ they belong to the span of $s^5,s^3p,sp^2$. The three admissible numerators
\[
 e_1^5=32s^5,\qquad
 e_1^3e_2=8s^5+16s^3p,\qquad
 e_1e_4=2sp^2
\]
already span it. In the first part they correspond to transgressing one $e_1$ in each product. They are also allowed in the second part. The extra elementary polynomial $e_5$ vanishes because one root is zero. Thus
\[
 \boxed{d_1=d_2=3.}
\]
The second dimension concerns Simons characters valued in $\R/\Z$. It supplies no additional real evaluation directions by this computation. All the indicated real evaluations kill $P_*$, whereas \eqref{answer} does not.
This agrees with the earlier lower bound of three in
\cite[Theorem 2, p.~309]{Framing}. In even codimension its
proof \cite[p.~324]{Framing} takes the subset realized in
\cite[Theorem 6.2]{Heitsch}. It does not assert that this subset
is a basis in codimension four.

Metoki \cite[pp.~591--592, Remark 3.4]{Metoki} explicitly notes
relations in Heitsch's example. For clarity, two relations
on the paired roots, with the signs obtained by substitution,
are
\begin{align*}
 e_1^5-4e_1^3e_2+8e_1^2e_3&=0,\\
 e_1^5-16e_1e_2^2-64e_1e_4+64e_2e_3&=0 .
\end{align*}
The last two signs on the second line differ from those in
\cite[(3.7)]{Metoki}. For example the roots $(1,1,1,1,0)$
give $(e_1,e_2,e_3,e_4)=(4,6,4,1)$, distinguishing the two
sign choices. These identities and $P_*=0$ are independent,
as seen from their coefficients, and exhaust the relations.
We use the residue formula itself for the rank count.

\subsection*{The inference in codimension four}
Hurder \cite[pp.~116--118, Theorem 2.2 and Remark 2.4]{Hu85}
selects a set $V_q$ by rational functions, recording a lower
bound of three elements on p.~116. For even codimension he
refers on p.~117 to Heitsch's Example 5.2, namely Example 2
of \S5. The proof of \cite[Theorem 2.7(b), p.~120]{Hu85}
then transfers the evaluations on this family to spheres.
We distinguish two readings of the notation of Remark 2.4.

Write $D_0=a^2b^2\rho$. If each Chern factor is separately
divided by $D_0$, the six denominators are $D_0$ to the
powers $2,2,3,3,4,5$, respectively. These functions do have
rank six. Distinct powers of $\rho$ separate the groups and
the two pairs within groups have independent numerators.
But rescaling $(a,b,\rho)$ by $t>0$ multiplies a product
of length $\ell$ by $t^{5-5\ell}$. The actual periods are
invariant under this rescaling by \eqref{roots}. Thus the
independence of these six functions cannot be transferred
to this family by Heitsch's formula.

With one denominator per monomial, Heitsch's computation
applies directly and gives rank three. Assigning a denominator
to each of the two blocks $c_i$ and $c_J$ would likewise give
a common denominator $D_0^2$ and rank three.
On p.~120 of \cite{Hu85} the isomorphism
$\xi:H^9(X')\to H^9(M)$ satisfies
$f_\lambda^*=\xi\circ g_\lambda^*$. Every linear relation on
the original manifold thus holds on $X'$ and persists on
pullback to a sphere, even after the common degree multiple
used to lift its normal data. With the common denominator
the missing step is the identification of $V_4$ with a full
basis in \cite[Remark 2.8, p.~119]{Hu85}. In each reading
the indicated inference requires additional input. The rank-three
calculation is consistent with Heitsch's variation theorem.
It leaves the lower bound of three intact. The double and
the two product directions supply the additional input
for the stated codimension-four conclusions.

\subsection*{Framed injectivity and variation in Fuks's account}
Fuks \cite[pp.~270--272, Theorems 5.7 and 5.8]{Fuks}
states two results for framed foliations. In his notation
$W_n$ is the Lie algebra of formal vector fields. By the
Gelfand--Fuks isomorphism its continuous cohomology is that
of the truncated framed Weil algebra denoted here by $W_n$
\cite[Theorem D.1]{BN}. Theorem 5.7 asserts injectivity
of the framed characteristic map. This would include
degrees nine and twelve here, and hence also unframed
injectivity in degree nine by the isomorphism in
Section~\ref{directions}. Injectivity alone gives the real
span of the periods. Joint surjectivity on integral cycles
requires a further argument.

Theorem 5.8 asserts that each class outside the image of
$H^*(W_{n+1})\to H^*(W_n)$ varies in a smooth one-parameter
family of framed foliations on a closed manifold. In our
case $H^9(W_5)=H^{12}(W_5)=0$
\cite[Corollary D.3(a),(c)]{BN}. Indeed, in degree nine
the differential on terms with one exterior letter is
untruncated in weight five, so their cycles are boundaries
by Koszul exactness. The only triple $y_1y_2y_3$ is not
closed. In degree twelve a Vey basis monomial would require
$i<j$ and $i+(7-i-j)>5$, which is impossible. Pure
polynomials are truncated and four letters have degree
at least sixteen.

To see the consequence, assume the variation assertion in
degree nine. Every nonzero linear combination of the six
classes then varies on some closed manifold. A difference
of two values in cohomology is detected by an integral
nine-cycle there. Along that family its period vector is
smooth by smooth choice of connections, so some velocity
pairs nontrivially with the given combination. The velocities
therefore span $\R^6$. Add six such curves with independent
velocities, using a separate parameter for each curve.
The inverse function theorem gives an open subset in the
joint period group, hence the whole of $\R^6$. Forgetting
the framing gives the integral assertion of
Theorem~\ref{periods}. Section~\ref{spheres} would then
give both spherical conclusions as well.

In degree twelve the same variation argument would give all
five periods on integral cycles. Degree twelve lies beyond
the Freudenthal range guaranteed by $5$-connectivity, so
our passage to spheres uses the change of framing in
Section~\ref{spheres}.

The proofs of both assertions in \cite{Fuks} invoke
Theorem 5.6, for which Fuks gives a sketch
\cite[pp.~179, 267--270]{Fuks}. Hurder discusses the
question of completing that argument in
\cite[pp.~16--17]{Survey}. Our proof uses neither assertion.

\end{document}